\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\title{Arbitrary Abelianization Growth along Cofinal Chains in Two-Relator Pro-\texorpdfstring{$p$}{p} Groups}
\author{requirebuzz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For every prime $p$ and prescribed exponent growth, we construct a two-generator, two-relator pro-$p$ group with finite abelianization in every open subgroup and a chain of open normal subgroups of all indices $p^n$, with trivial intersection, whose abelianizations have the prescribed large elementary cyclic factors. The construction answers the cofinal-chain question following Theorem~1 of Nikolov. It separates finite lists of power relations that control auxiliary rational ranks from deeper changes to the two actual relators. The group can be chosen of cohomological dimension two.
\end{abstract}

\begin{theorem}\label{main}
Let $p$ be a prime, let $f:\mathbb N\to\mathbb N_{\ge1}$ be arbitrary, and let $g:\mathbb N\to[1,\infty)$ tend to infinity. There is an infinite two-generator, two-relator pro-$p$ group $G$ of cohomological dimension two, such that every open subgroup of $G$ has finite abelianization. There is a descending chain of open normal subgroups $G_n$ with $[G:G_n]=p^n$ and $\bigcap_nG_n=1$ such that, for all sufficiently large $n$,
\[
 G_n^{\mathrm{ab}}\twoheadrightarrow
 (\mathbb Z/p^{f(n)}\mathbb Z)^{\max(1,\lfloor p^n/g(n)\rfloor)} .
\]
Here abelianizations in the pro-$p$ category are taken with closed commutator subgroup.
\end{theorem}

Nikolov \cite[Theorem 1 and the paragraph following it]{nik} constructed chains of open normal subgroups with arbitrarily fast torsion growth in two-generator, two-relator pro-$p$ groups, and asked whether the intersection of such a chain can be trivial. Taking $f$ larger than the prescribed lower bound in that question and discarding a finite initial segment gives an affirmative answer. We do not claim a corresponding construction for finitely presented discrete groups.

\section{Auxiliary power relations and rational homology}
Let $F$ be the free pro-$p$ group on $x,y$. Write $P_1=F$ and $P_{j+1}=\overline{P_j^p[P_j,F]}$ for its lower $p$-central series. The $P_j$ are open normal, descending and cofinal. The latter follows by evaluating the series in any finite $p$-group quotient, where it terminates.

\begin{lemma}\label{rank}
Let $R$ be the closed normal subgroup generated by a finite list $z_\ell^{p^{a_\ell}}$ in $F$, with $\sum_\ell p^{-a_\ell}\le\epsilon<1$. There are arbitrarily deep open normal subgroups $W=RP_t$ above $R$ such that, for every open subgroup $V$ with $R\subset V\subset W$,
\[
 \dim_{\mathbb Q_p}\bigl((V/R)^{\mathrm{ab}}
           \otimes_{\mathbb Z_p}\mathbb Q_p\bigr)
 \ge 1+(1-\epsilon)[F:V].
 \tag{1}
\]
\end{lemma}
\begin{proof}
Choose $t$ so that every listed base having order exactly $p^{a_\ell}$ in $F/R$ still has that order in $F/W$. This is possible for all sufficiently large $t$, because these are finitely many conditions on nonidentity elements of $F/R$. Let $A$ be the closed image of $R$ in $V^{\mathrm{ab}}$. If the order of $z_\ell$ in $F/R$ is smaller, its relator is the $p$th power of an element already in $R$, as are its conjugates, so these contribute trivially to $A/pA$. Otherwise, the right action of $z_\ell$ on $V\backslash F$ has all orbits of length exactly $p^{a_\ell}$. They project to orbits of that length on $W\backslash F$ and cannot be longer since $z_\ell^{p^{a_\ell}}\in R$. The relator conjugates indexed by one orbit have the same image in $V^{\mathrm{ab}}$: moving within the orbit multiplies a representative by a power of $z_\ell$, and changing a representative within a left $V$-coset conjugates by an element of $V$. Thus $A/pA$ is generated by at most $[F:V]\epsilon$ elements. Since $A$ is a submodule of the finite free $\mathbb Z_p$-module $V^{\mathrm{ab}}$, Nakayama's lemma gives the same rank bound. The pro-$p$ Schreier formula gives $\operatorname{rank}V^{\mathrm{ab}}=1+[F:V]$, proving (1). In particular $F/R$ cannot be finite: if it were, take $V=R$ and $W=R$ sufficiently deep. Hence the indices of $RP_t$ are unbounded.
\end{proof}

We also use the following elementary rational generation fact. If $U\triangleleft F$ is open and $Q=F/U$, the module $U^{\mathrm{ab}}\otimes\mathbb Q_p$ is generated over $\mathbb Q_p[Q]$ by two elements. In the finite Cayley covering of the bouquet of two oriented loops, its rational first homology is the kernel of the boundary on $\mathbb Q_p[Q]^2$. This follows from the Schreier basis: a spanning tree gives exactly the same edge-cycle basis for the abelianization of the open subgroup, after $p$-completion and scalar extension. Averaging an ordinary projection to the kernel over $Q$ gives a $\mathbb Q_p[Q]$-linear projection. The images of the two standard basis vectors generate the kernel. Multiplying by a sufficient power of $p$ gives two elements represented by words in $U$. Consequently, if $r_1,r_2\in U$ are current relators, one may change them to $y_j^{p^M}r_j$, $j=1,2$, with fixed $y_j\in U$, so that their new images and all $F$-conjugates span $U^{\mathrm{ab}}\otimes\mathbb Q_p$. Indeed choose the two $y_j$ by the generation fact. A maximal minor of the columns of translates of $[r_j]+z[y_j]$ is a polynomial in $z$ with nonzero highest coefficient. It is nonzero for all sufficiently large $M$ at $z=p^M$. Nonvanishing of this minor is open in the two relators.

\section{The two-relator limit}
Fix $\epsilon<1$ and choose $m=p^a$ large with $m^{-1}<\epsilon$, $m\ge3$. Start with $R_1=\overline{\langle\!\langle x^m\rangle\!\rangle}$ and take the initial two relators to be
\[
 [[x^m,y],[x,y]],\qquad [[[x^m,y],y],y].
\]
They belong to $R_1$. In the Magnus expansion over $\mathbb F_p$, with $X>Y$ and degree-lexicographic comparison of monomials, the initial homogeneous terms have degree $m+3$ and largest words
\[
 X^mYXY,\qquad X^mYYY .
\]
Indeed $(1+X)^m=1+X^m$, and the commutator at each step gives the commutator of the lowest homogeneous parts. Its lexicographically largest word comes from the indicated order of the factors, which has strictly longer leading run of $X$ than the reverse. The two displayed words have equal length, are distinct, and have no proper suffix equal to a proper prefix (including of themselves): the only run of $m$ letters $X$ is at the beginning, and shorter prefixes ending in that run cannot be suffixes since both words end in $Y$. Their initial forms are therefore strongly free by Anick's criterion and G\"artner \cite[Theorems 2.11, 3.5]{gart}. All subsequent changes will preserve those initial forms, by requiring the changes to lie in the next ordinary Zassenhaus term. This keeps the two relators minimal and gives cohomological dimension two.

For an induction, let $N_i$ be the closed normal subgroup generated by the two current relators at the start of stage $i$. Maintain $N_i\subset R_i$, where $R_i$ is generated as in Lemma \ref{rank}, and keep the total cost below $\epsilon$ by adding lists with summable costs. Put $\delta=1-\epsilon$. Choose $W_i=R_iP_{t_i}$ as in Lemma \ref{rank}, and put $U_i=W_i\cap N_iP_i$. At each stage make the choices sufficiently deep that $W_i$ and $U_i$ decrease strictly and, for $n_i=\log_p[F:U_i]$,
\[
 g(n)\ge [F:P_{i+1}]/\delta \qquad(n\ge n_i).
 \tag{2}
\]
This can be achieved since $g(n)\to\infty$ and the indices allowed in Lemma \ref{rank} are unbounded.

Choose the two words $y_1,y_2\in U_i$ for the rational generation fact with $U_i$. Add their $p^{a_i}$th powers as auxiliary relators to define $R_{i+1}$ from $R_i$, with $a_i$ so large that both powers lie in $W_i\cap P_{i+1}$ and their costs fit the summable budget. First choose $W_{i+1}=R_{i+1}P_{t_{i+1}}$ inside $W_i$ satisfying Lemma \ref{rank} and the required index, and then define
\[
 U_{i+1}=W_{i+1}\cap N_iP_{i+1}.
\]
This is open normal and contained in $U_i$. Choose the index of $W_{i+1}$ larger than that of $U_i$ to ensure strictness. Now choose $M_i\ge a_i$ (strictly increasing), so large that $M_i\ge n+f(n)$ for $n_i\le n\le n_{i+1}$, that every $p^{M_i}$th power in $F$ belongs to $U_{i+1}\cap P_{i+1}$ and the Zassenhaus term already specified, and that all previously secured nonvanishing minors are preserved by changes at this level. These membership and preservation requirements are satisfied by taking powers in sufficiently deep open normal kernels: a finite $p$-group quotient has bounded exponent. Also choose $M_i$ so that changing the relators by left multiplication by $y_j^{p^{M_i}}$ makes their conjugates span the rational abelianization of $U_i$, using the rational generation fact. Define $N_{i+1}$ from the two changed relators. The changes lie in $R_{i+1}$ and in $P_{i+1}$, so $N_{i+1}\subset R_{i+1}$ and $N_{i+1}P_{i+1}=N_iP_{i+1}$. Thus the advance choice of $U_{i+1}$ agrees with its indicated definition at the next stage. Select an open normal neighborhood kernel after each stage in which future changes preserve its new nonzero minor; imposing the finitely many previously selected kernels at each stage ensures permanence in the limit.

The two relators converge, since changes lie in $P_{i+1}$. Write $N$ for their closed normal closure. Then $NP_i=N_iP_i$, $N\subset U_i$, and $\bigcap_iU_i=N$; the last identity follows from $\bigcap_i NP_i=N$, by closedness and cofinality. By persistence of the minors, every $U_i/N$ has finite abelianization. Every open subgroup of $F/N$ contains some $U_i/N$, and if a subgroup has an open subgroup with finite abelianization then its own abelianization is finite (the image of the smaller subgroup is finite and of finite index). Thus $G=F/N$ has the required finiteness. It is infinite since the indices $[F:U_i]$ are unbounded. The preserved initial forms give the claimed cohomological dimension.

\section{The lower bounds at every index}
Let $U_{i+1}\subset U\subset U_i$ be open and put $n=\log_p[F:U]$. We can use nonnormal $U$ for the estimate. Put $V=UR_i$ and let $A$ be the maximal free $\mathbb Z_p$ quotient of $(V/R_i)^{\mathrm{ab}}$. Since $R_i\subset V\subset W_i$, Lemma \ref{rank} gives $\operatorname{rank}A\ge1+\delta[F:V]$. The natural map $U\to A$ is surjective because $U$ maps onto $V/R_i$.

Every $p^n$th power in $F$ lies in $U$ (indeed in its core): the action of a cyclic $p$-group on $p^n$ cosets has cycles of $p$-power length at most $p^n$. Thus each $p^{M_i}$th power, and every $F$-conjugate of one, maps to $p^{M_i-n}A$ under the map from $U$. All relator changes from stage $i$ onward are products of such powers, since $M_j\ge M_i$ for $j\ge i$. The stage-$i$ relators and their conjugates already lie in $R_i$. Continuity and closedness therefore imply that every conjugate of the limiting relators maps to zero in $A/p^{M_i-n}A$. In particular,
\[
 (U/N)^{\mathrm{ab}}\twoheadrightarrow A/p^{M_i-n}A.
\]
Also $R_i\cap P_{i+1}\subset U_{i+1}$, by the advance definition of that subgroup. Thus $[V:U]\le [F:P_{i+1}]$, and (2) implies
\[
 \operatorname{rank} A\ \ge\
 1+\frac{\delta p^n}{[F:P_{i+1}]}
 \ \ge\ 1+\frac{p^n}{g(n)}.
\]
Our choice of $M_i$ provides $M_i-n\ge f(n)$, proving the claimed quotient for every $U$ in the interval.

Finally refine each interval of open normal subgroups $U_{i+1}\subset U_i$ by normal subgroups of successive index $p$. Such refinements exist in finite $p$-group quotients: a nontrivial normal subgroup meets the center nontrivially and hence contains a central subgroup of order $p$, after which one uses induction on the quotient. Refine the finite initial interval from $F$ to $U_1$ in the same way. The resulting chain in $F/N$ has every index $p^n$, is cofinal by the intersection already proved, and satisfies the estimate off the finite initial interval. This completes Theorem \ref{main}.

\noindent AI assistance was used.
\end{document}